\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,array,booktabs,graphicx}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{16364D}
\definecolor{sea}{HTML}{006D70}
\definecolor{rust}{HTML}{AA451D}
\usepackage[hidelinks,pdfauthor={},pdfcreator={},pdfproducer={},pdftitle={Sharp concentration tails for weakly reversible stochastic reaction networks}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}
\newtheorem*{defn}{Definition}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\e}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\del}{\Delta}

\newcommand{\HH}{\mathcal H}
\newcommand{\bb}{\mathcal B}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\allowdisplaybreaks[2]
\newcommand{\PalomarID}{}
\newcommand{\leanname}[1]{\texttt{\detokenize{#1}}}
\title{Sharp concentration tails for weakly reversible\\[4pt] stochastic reaction networks}
\author{}
\date{12 December 2026}
\makeatletter
\renewcommand{\maketitle}{
\begin{center}
\vspace*{.6em}
{\LARGE\bfseries\@title\par}
\ifx\@author\empty\else\vspace{1em}{\large\begin{tabular}{c}\@author\end{tabular}\par}\fi
\vspace{1em}
\@date
\end{center}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
How likely is a weakly reversible stochastic reaction network to reach total concentration $R$ by time $H$ in the containment problem of Agazzi, Dembo and Eckmann? For mass-action kinetics and bounded initial concentration, we bound this probability for every $H\ge0$ by
\[
 (1+H)\exp\{-(1-\zeta)VR\log R\}.
\]
For every $0<\zeta<1$ the threshold on $R$ is independent of the volume scale $V\ge1$. Rate coefficients may vary predictably in fixed positive intervals. A finite auxiliary network lets us compare the crossing and initial test values through the zero stock. The unknown initial value then cancels. The bound implies nonexplosion and compact containment over exponentially long intervals. If the conditional mean time to return to a bounded region grows at most polynomially, the estimate holds on windows starting at any deterministic time and in equilibrium. Immigration and death attain the leading exponent, including its dependence on window length. We also derive subsequential stationary large deviations up to feasible faces and certify a one-day crossing probability under rate uncertainty. Lean verifies the uniform finite test and the crossing and nonexplosion theorems for jump laws specified by stopped compensation identities.
\end{abstract}
\medskip
{\small\noindent\emph{Keywords.} Stochastic reaction networks, weak reversibility, first passage, stationary tails.\par
\par}

\section{Introduction}
How far can the total concentration of a stochastic reaction network travel during a given observation window? Even when every fixed process is positive recurrent, a tail bound with an uncontrolled volume-dependent constant may give no answer at a fixed concentration. A bound restricted to $R\ge V^\beta$ for each fixed $\beta>0$ leaves the same issue. To make the probability smaller than $e^{-LV}$ for any prescribed $L$, one wants to choose a radius once and then let $V$ grow.

The scale $VR\log R$ already appears in the simplest example. With immigration at rate $V$ and unit per-particle death, the stationary count is Poisson with mean $V$. A count near $VR$ then has log probability $-VR\log R+O(VR)$. Our question is how much of that decay survives when several species interact and the rates can respond to the entire history.

Two obstacles arise in trying to prove the bound directly. Near a coordinate face, the reaction that should decrease a test function may lack a reactant. Even if one finds a useful test, its values at the initial and crossing states may differ by an unknown factor. We handle the first problem on an auxiliary network with a conserved population. Each fixed population gives a finite state space, but the estimates must work for every population size.

The second problem suggests returning to the starting stock. At a crossing, an auxiliary mode removes particles one at a time and then rebuilds the initial composition. A counter increases at each removal and decreases at each addition. The net gain is exactly the excess count at the crossing. Reading the generator inequalities along this return compares the two unknown test values. A discount in the original clock then lets us cancel the initial value.

\paragraph{Earlier results.}
Cappelletti and Cuniberti \cite{CC} prove positive recurrence with bounded positive state-dependent rate coefficients. In Section~\ref{sec:prep} we extend their height and preparation method to signed outputs. Peng, Deng, Zou and Li \cite{PD} prove a factorial occupation bound at fixed volume using a finite family of affine functions to select local tests. Here the logarithmic prices range over an unbounded set. We need to control both the number of nearby prices and the total error from distant ones.

Agazzi, Dembo and Eckmann \cite[Lemma 2.1]{ADE} establish exponential-window compact containment under their generator hypothesis A.1(a). Here weak reversibility suffices for a quantitative bound with predictable coefficients, independent radius and volume thresholds and an explicit leading exponent. We do not infer a sample-path large-deviation principle. Appendix~\ref{ap:rate} concerns subsequences of stationary measures. It complements the potential calculations of Anderson et al.~\cite{ACGW} for complex-balanced and birth--death systems. Selecting a single limit generally requires more structure, as in the framework of Puhalskii \cite{Puh}.

\paragraph{Guide to the proof.}
Section~\ref{sec:model} states the crossing and late-window results. Section~\ref{sec:simulation} deduces the first from a finite test, and Section~\ref{sec:late} treats late observations and sharpness. Readers interested in the probability bounds can go from there to Sections~\ref{sec:consequences}--\ref{sec:risk}, where we contrast the qualitative onset radius with an explicit one-day calculation. Sections~\ref{sec:price}--\ref{sec:glue} prove the finite test. Both that proof and the crossing theorem are self-contained. The recovery bound \eqref{eq:R} is a separate hypothesis throughout.

\paragraph{Main results and proof status.}
\begin{enumerate}
\item Theorem~\ref{th:A} gives the finite-horizon bound. Lean proves it from the network and stopped jump law.
\item Theorem~\ref{th:B} and Corollary~\ref{cor:stationary} extend the result under recovery. Lean checks the recursion from the three probability comparisons.
\item Theorem~\ref{th:M} supplies a test uniform in hidden population. Lean checks both cases of its construction.
\item Section~\ref{sec:risk} gives a numerical enclosure and a sharp stationary tail for a specific chain. Lean verifies the analytic enclosure from cut balances and solves the stationary balance equations.
\end{enumerate}

\section{Model and results}\label{sec:model}
Write $\N=\{0,1,\ldots\}$, $|n|=\sum_i |n_i|$ and $(b)_j=b(b-1)\cdots(b-j+1)$, with $(b)_0=1$ and $(b)_j=0$ if $0\le b<j$. A finite graph on complexes in $\N^d$ has labelled arrows $e:y\to y'$ with increments $\nu_e=y'-y$. We omit self-loops. The graph is weakly reversible if every arrow lies on a directed cycle. Thus a step from $u+y$ to $u+y'$ has a legal return word carrying the same unused stock $u$ throughout. Put $q=\max(1,\max_y|y|)$. The empty network is trivial.

At volume scale $V>0$ the count process $N$ has predictable mark intensities, at pre-jump state $n$,
\[
 \lambda_e(t,n)=V k_e(t)(n)_y V^{-|y|},\qquad
 (n)_y=\prod_j(n_j)_{y_j},\qquad
 0<\underline k_e\le k_e(t)\le\overline k_e<\infty .
\]
We use the usual simple marked counting process convention, with no simultaneous jumps and these compensators up to finite-set exits. The bounds on coefficients are fixed. History dependence is allowed. Define
\[
 r(n)=|n|/V,\qquad \tau_R=\inf\{u:r(N_u)\ge R\},\qquad L_R=VR\log R .
\]
The scale $V$ converts a concentration unit to a count. It need not equal a physical volume in litres.

\begin{thm}[Crossing from bounded concentration]\label{th:A}
For $C_0<\infty$ and $0<\zeta<1$ there is $R_0$ depending only on these constants, the graph and the coefficient box such that for $V\ge1$, $R\ge R_0$ and $H\ge0$,
\begin{equation*}\tag{A}\label{eq:A}
 \sup_{|s|\le C_0 V,\,k}\PP_s(\tau_R\le H)
 \le \min\{1,(1+H)e^{-(1-\zeta)L_R}\}.
\end{equation*}
Every such process is nonexplosive. For any $a,b>0$ one fixed $R$ suffices to make the probability of crossing by $e^{aV}$ at most $e^{-bV}$ for every $V\ge1$.
\end{thm}

\smallskip\noindent\emph{Proof idea and scope.}
Discount the original process and compare its test values by a reset through zero. Lean derives the two mode inequalities and the crossing bound from the graph and the stopped compensation identities. For a common sequence of jumps it then rules out finite accumulation. Appendix~\ref{ap:formal} specifies the law used in this argument.

\paragraph{Recovery hypothesis.}
For the family under consideration suppose there is a bounded concentration region $U$ and constants $C,b,V_0$ such that at every deterministic time $v$, uniformly for $V\ge V_0$,
\begin{equation*}\tag{R}\label{eq:R}
 \E\!\left[\inf\{u\ge0:N_{v+u}/V\in U\}\mid\mathcal F_v\right]
 \le C(1+V+|N_v|)^b .
\end{equation*}
Only this first moment will be used.
\begin{thm}[Late windows]\label{th:B}
Fix $C_0<\infty$ and $0<\zeta<1$. Under \eqref{eq:R}, for $V\ge\max(1,V_0)$, all sufficiently large $R$ independently of $V$, and every $H\ge0$,
\begin{equation*}\tag{B}\label{eq:B}
 \sup_{|s|\le C_0V,\,k,\,t\ge0}
 \PP_s\left(\sup_{t\le u\le t+H}r(N_u)\ge R\right)
 \le\min\{1,(1+H)e^{-(1-\zeta)L_R}\}.
\end{equation*}
The supremum is over the indicated family and deterministic start times. On each autonomous communicating class admitting a bounded-concentration start, the estimate also holds in equilibrium. For periodic Markov rates it holds from every phase of the periodic law.
\end{thm}

\smallskip\noindent\emph{Proof idea and scope.}
Look back until a return is likely, and charge excursions to a larger radius. The declaration \leanname{late_from_blocks} handles the resulting recursion and the shift by one jump. The probabilistic comparisons and passage to equilibrium are proved on paper.

\subsection{The stationary consequence}
\begin{defn}[Eligible class]
Let $S=\operatorname{span}_{\R}\{\nu_e\}$ and let a communicating class lie in $V(c_V+S)$ with $c_V$ in a fixed compact subset of $(0,\infty)^d$. Fix a basis $v_j$ of $S$ chosen among the increments. Eligibility requires one state with all coordinates at least
$1+\sum_j\norm{v_j}_\infty+\max_{y,i}y_i$.
\end{defn}

\begin{lem}[Uniform anchor]\label{le:anchor}
For all sufficiently large $V$, every eligible class contains a stock $o$ with
$\norm{o-Vc_V}_\infty\le\sum_j\norm{v_j}_\infty$.
\end{lem}
\begin{proof}
Join the stock in the definition to $Vc_V$ by a segment. Express the displacement in the chosen basis and round each coefficient towards zero along the segment. Execute the unit changes successively, breaking ties one at a time. At word boundaries the deviation is at most $\sum_j\norm{v_j}_\infty$. Negative changes use lifted returns. For large $V$ both endpoints, hence the segment, have enough particles in every coordinate to start each word. The final stock gives the stated bound.
\end{proof}

\begin{cor}[Uniform stationary tails]\label{cor:stationary}
Suppose \eqref{eq:R} holds uniformly on the eligible family. For every $L>0$ there are a fixed radius $R_L$ and a volume threshold $V_L$ such that
\[
 \sup_{\Gamma_V,\,k}\pi_{V,\Gamma_V,k}\{|n|\ge R_L V\}\le e^{-LV}
 \qquad(V\ge V_L),
\]
where the supremum ranges over eligible classes and autonomous rate choices, including state feedback.
\end{cor}
\begin{proof}
Lemma~\ref{le:anchor} gives a common bound on the starting concentrations. Use Theorem~\ref{th:B} in equilibrium at $H=0$ and choose $R_L$ above its threshold with $(1-\zeta)R_L\log R_L>L$.
\end{proof}
\emph{Scope.} The anchor and corollary have conventional proofs. The anchor supplies a bounded starting concentration. Recovery remains an assumption even for eligible classes. The crossing estimate \eqref{eq:A} holds without eligibility or recovery.

\paragraph{An example beyond complex balance.}
Consider $\varnothing\rightleftarrows A$, $\varnothing\rightleftarrows B$ and $2A\rightleftarrows3B$, with all rate constants one except for $2A\to3B$, whose constant is two. Complex balance at $A$ and $B$ would force both concentrations to equal one, leaving unequal fluxes at $2A$. Even the upward rate of the total count differs at $(2,0)$ and $(0,2)$. Theorem~\ref{th:A} applies directly, and \eqref{eq:R} suffices for Theorem~\ref{th:B}.
\section{A finite test and the cost of a crossing}\label{sec:simulation}
At a crossing we know the stock $n$ has total $m\ge RV$, but we do not know how the test value there compares with its value at the starting stock $s$. To compare them, first remove all $m$ particles and then rebuild $s$. A counter that records removals minus additions gains exactly $m-|s|$. The finite test below turns that gain into a factor $x^{\theta(m-|s|)}$, with $x=R$ and $\theta$ just below one.

An auxiliary graph has complexes $(a,i)$, where $a$ is a hidden count vector and $i\in\N$ is an output coordinate. Every hidden complex has the same total $p$. An edge changes hidden stock $l$ to $l'=l+a'-a$ when $l\ge a$ and adds $i'-i$ to a signed counter. There is no availability constraint on this counter. Keep labels with $l'=l$ since they can change the counter. A projected class is a communicating class of the hidden stock alone. An allowed row at $l$ chooses one coefficient in its prescribed interval for each enabled label.
\begin{thm}[Uniform finite test]\label{th:M}
For each such finite weakly reversible graph there is $\e_0>0$ with the following property. Fix $1-\e_0<\theta<1$ and then choose the positive coefficient intervals. There is a threshold $x_0$ depending on the graph, tilt and intervals such that each $x\ge x_0$ admits one function $h>0$ satisfying, at every hidden stock of every total and for every allowed row,
\begin{equation*}\tag{M}\label{eq:M}
 \sum_e \kappa_e(l)(l)_a x^i
      \left[x^{\theta(i'-i)}h(l')-h(l)\right]\le0 .
\end{equation*}
\end{thm}
\smallskip\noindent\emph{Proof idea and scope.}
A potential suffices when every closed path has zero output. Otherwise we build local tests on a logarithmic scale and sum them. Lean verifies both constructions, including the uniform choice of pressure threshold (Appendix~\ref{ap:formal}).

One way to read \eqref{eq:M} is that $x^{\theta C}h(l)$ is a supermartingale along the embedded chain, where $C$ is the cumulative output. We use the inequality directly. In mode $D$ it gives a discount in the original clock. In mode $E$ it compares test values pointwise along the return through zero. Only the original process runs until the crossing or deadline. Sections~\ref{sec:price}--\ref{sec:glue} prove Theorem~\ref{th:M}.

\subsection{Simulation and reset}
The two modes must share a single test. We therefore put them in the same weakly reversible graph and connect them by a pair of switches (Figure~\ref{fig:reset}).

\paragraph{Keeping the total fixed.}
A reaction with $i$ reactants contributes a factor $V^{-i}$ to its jump weight. We need to reproduce that factor while giving every hidden complex the same size. The idea is to replace two reserve particles by one particle from a larger pool each time we add an original reactant. This keeps the size fixed and changes the reserve weight by a factor comparable to $1/V$.

Introduce reserve species $B,C,F$, modes $D,E$ with one mode particle, a spectator $W$, switch species $Z,Y_{\rm sw}$, and output $A$. Set
\[
 Y(y)=y+(q-|y|)(B+C)+|y|F.
\]
With $m=|n|$, put $N_*=\ceil{8RV}$ and $w=\ceil{1+H}$. The table below separates the species that set the rates from those that control when the simulation ends.

\begin{center}\small
\begin{tabular}{@{}llp{.47\linewidth}@{}}
\toprule
Variable & Count or value & Purpose\\\midrule
$B,C$ & $N_*-m$ each & Supply two reserve factors per unused place.\\
$F$ & $\ceil{N_*^2/V}+m$ & Supply one factor of order $N_*^2/V$ per reactant.\\
$D,E$ & One particle in total & Select simulation ($D$) or reset ($E$).\\
$A$ & Signed counter, initially zero & Count removals minus additions during reset.\\
$W$ & $w$ & Multiply nonswitch rates in both modes by $w$.\\
$Z,Y_{\rm sw}$ & $(2q+1,w)$ in $D$ & In $E$ the pair becomes $(2q,w+1)$, accelerating the return switch.\\
\bottomrule
\end{tabular}
\end{center}

The simulation, reset and switch arrows respectively are
\begin{align*}
 D+Y(y)+W &\longrightarrow D+Y(y')+W,\\
 E+Y(e_j)+W &\rightleftarrows E+Y(0)+W+A,\qquad 1\le j\le d,\\
 D+(2q+1)Z &\rightleftarrows E+2qZ+Y_{\rm sw}.
\end{align*}
Here $e_j$ is a coordinate unit vector. This is a fixed weakly reversible graph of hidden degree $2q+2$. We use pressure $x=R$. Start in $D$ with the counts in the table. Every arrow preserves the reserve identities because an increase of one in $m$ removes one particle from each of $B,C$ and adds one to $F$. The combined reserve weight at a source of size $i$ is therefore comparable to
\[
 N_*^{2(q-i)}(N_*^2/V)^i=N_*^{2q}V^{-i}.
\]
We correct the remaining bounded factor exactly. For $i=|y|$ define
\[
 A_i(m)=\frac{(N_*-m)_{q-i}^2(\ceil{N_*^2/V}+m)_i V^i}{N_*^{2q}}.
\]
For $m\le RV+q$ and large $R$, all factors for $B,C$ are in $[N_*/2,N_*]$ and those for $F$ are in $[N_*^2/(2V),2N_*^2/V]$. Hence $2^{-2q}\le A_i\le2^q$. Use coefficients $k_e/A_i$ in $D$, $1/A_i$ in $E$ with $i$ the original source size, and unit switch coefficients. Extend arbitrarily in the same fixed enlarged box elsewhere. Only after fixing this graph and box do we choose $\theta$, then the threshold on $R$.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\node[ink] at (3.25,3.34) {\textbf{Simulation} \quad $D$};
\node[sea] at (10.6,3.34) {\textbf{Reset comparison} \quad $E$};
\draw[ink!65,->] (.35,.25)--(.35,2.98) node[right] {count};
\draw[ink!55,dashed] (.35,2.18)--(6.45,2.18);
\node[ink,above] at (1.45,2.18) {$RV$};
\draw[ink,thick] (.75,1.1)--(1.7,1.1)--(1.7,1.4)--(2.4,1.4)--(2.4,1.15)--(3,1.15)--(3,1.7)--(4.3,1.7)--(4.3,1.5)--(5.5,1.5)--(5.5,2)--(6.45,2)--(6.45,2.64);
\fill[ink] (.75,1.1) circle (2pt) (6.45,2.64) circle (2pt);
\node[ink,below] at (1,1.06) {$D(s)$};
\node[ink,left] at (6.36,2.67) {$D(n)$};
\node[ink] at (3.95,.42) {first crossing at $m=|n|\ge RV$};
\draw[rust,thick,->] (6.55,2.64)--(7.65,2.64);
\node[sea,right] at (7.76,2.67) {$E(n)$};
\draw[sea,thick,->] (7.73,2.64)--(10.05,.55);
\draw[sea,thick,->] (10.05,.55)--(13.45,1.1);
\node[sea,below] at (10.05,.51) {$E(0)$};
\node[sea,above] at (13.65,1.12) {$E(s)$};
\node[sea] at (11.15,2.18) {removals $(+m)$};
\node[sea] at (11.15,1.57) {additions $(-|s|)$};
\draw[rust,thick,->] (13.45,1.05)--(13.45,-.48)--(.75,-.48)--(.75,.53);
\node[fill=white,text=rust] at (7.1,-.48) {return to $D(s)$ \qquad net output $m-|s|$};
\end{tikzpicture}
\caption{The comparison in \eqref{eq:return}. The left panel shows the original stock up to a crossing. The right panel traces inequalities between test values through zero. The switches connect the two modes at the same stock. No random reset needs to occur.}\label{fig:reset}
\end{figure}

Write $D(n),E(n)$ for the two values of $h$ at stock $n$ and $\Lambda$ for the total original rate in the chosen row. The nonswitch rates in both modes share the factor $wN_*^{2q}/V$. Dividing the switch rates $(2q+1)!$ and $(2q)!(w+1)$ by this factor gives $c$ and $r$, respectively. Put
\[
 t=R^\theta,\qquad a=RV,\qquad
 c=\frac{(2q+1)!\,V}{wN_*^{2q}},\qquad
 r=\frac{(2q)!(w+1)V}{wN_*^{2q}} .
\]
The letter $r$ here denotes the reverse switch rate in death-rate units. Dividing \eqref{eq:M} by $wN_*^{2q}/V$ gives, for the original generator $\mathcal L$ at any allowed row,
\begin{align}
 \mathcal LD(n)+c(E(n)-D(n))&\le0,\label{eq:sim}\\
 rD(n)+t\sum_i n_i E(n-e_i)+\frac at\sum_i E(n+e_i)
 &\le (r+m+da) E(n).\label{eq:reset}
\end{align}
Terms with zero multiplicity are omitted. We use only stocks reachable from the start by simulation or reset. All the reset stocks up to $K=\lfloor RV+q\rfloor$ communicate via zero, and switching gives the corresponding simulation stocks. Successors just beyond this cap are available by the reserve margin.

\paragraph{The price of switching.}
Put $B=r+K+da$ and let $L=1+\sup\Lambda/c$, with the supremum over the indicated rows up to $K$. Positivity in \eqref{eq:sim} gives $E(n)\le L D(n)$, even if the original row is empty. By \eqref{eq:reset}, $D(s)\le (B/r)E(s)$. Only $L$ carries the duration factor $w$, since $r$ is comparable to $V/N_*^{2q}$ uniformly in $w$.

\paragraph{Returning through zero.}
The death sum in \eqref{eq:reset} has total multiplicity $m$. For $m>0$ at least one legal deletion satisfies $tmE(n-e_i)\le BE(n)$. Iterating and using the exponential series yields
\[
 t^m E(0)\le \frac{B^m}{m!}E(n)\le e^B E(n).
\]
Each prescribed birth costs at most $Bt/a$ in the other direction, so $E(s)\le(Bt/a)^{|s|}E(0)$. Thus every first-crossing stock $n$ satisfies
\begin{equation}\label{eq:return}
 t^{\ceil{RV}}D(s)\le (B/r)(Bt/a)^{|s|}e^B L D(n).
\end{equation}
The unknown starting value will cancel. Taking the cheapest individual death at each step without its multiplicity would lose the factorial in this calculation.

\subsection{Discounted occupation}
\begin{proof}[Proof of Theorem~\ref{th:A} given Theorem~\ref{th:M}]
Set $\sigma=H\wedge\tau_R$. Compensation on the finite stopped set gives, for every nonnegative test $f$,
\[
 \E_s[e^{-c\sigma}f(N_\sigma)]
 =f(s)+\E_s\int_0^\sigma e^{-cu}(\mathcal L_u f-cf)(N_{u-})\,\dd u.
\]
Equivalently, sum over stocks using discounted expected occupation times and the corresponding occupation-weighted mean rates. The coefficient intervals are convex, so the averaged rows are allowed. At a stock of zero occupation any allowed row will do. Keeping only the boundary mass on the left gives the inequality used in the formal proof.

For $f=D$, \eqref{eq:sim} gives $\mathcal L_u D-cD\le -cE\le0$ since $E>0$. Substituting \eqref{eq:return} on the boundary and cancelling $D(s)>0$ gives
\[
 \PP_s(\tau_R\le H)t^{\ceil{RV}}
 \le e^{cH}(B/r)e^B L(Bt/a)^{|s|}.
\]
Here $cH=O(1)$, $B=O(VR)$, $B/a=O(1)$, and $B/r$ and $L/w$ are polynomially bounded in $VR$ by the rate estimates. Since $w\le2(1+H)$, the factors preceding $(Bt/a)^{|s|}$ are at most $(1+H)e^{MVR}$ for a fixed $M$. Choose $\theta\ge1-\zeta/4$ allowed by \eqref{eq:M}. Increase $R_0$ until $B/a\le R$, $8C_0\le\zeta R$ and $2M\le\zeta\log R$. The starting cost uses at most $\zeta L_R/4$ in the logarithm and the other losses at most $\zeta L_R/2$. This proves \eqref{eq:A}.

Explosion within a bounded time requires leaving every finite set, since rates on finite sets are bounded. Letting $R\to\infty$ proves nonexplosion. For any fixed $0<V<1$ the same conclusion follows by absorbing $V^{1-|y|}$ into new coefficient intervals at unit scale. For the exponential-time assertion choose $(1-\zeta)R\log R\ge a+b+\log 2$ in \eqref{eq:A}. Indeed $\log(1+e^{aV})\le aV+\log 2\le(a+\log 2)V$ for $V\ge1$.
\end{proof}

\paragraph{A jump budget.}
There is also a discrete version. Use $w=1+J$ for $J\ge1$. At a nonempty row the conditional mean of $D$ after one jump is at most $(1+c/\Lambda)D$ by \eqref{eq:sim}, with $c/\Lambda\le C V^q/(wN_*^{2q})\le C/w$. If rates vary while waiting, integrate this row inequality against the probability of the next mark by compensation. A missing jump below the threshold contributes zero to success. Freezing at a hit and iterating at most $J$ times costs at most $(1+C/w)^J\le e^C$. Thus \eqref{eq:return} bounds the probability of crossing within $J$ jumps by
\[
 C(1+J)(VR)^C\exp\{-\theta(R-C_0)V\log R+C VR\}.
\]

\section{Late observations and sharpness}\label{sec:late}
\begin{proof}[Proof of Theorem~\ref{th:B}]
When applying \eqref{eq:A}, enlarge its initial concentration bound to include $U$. For fixed $V$ let $p_t(R)$ be the supremum of the one-time tail over the stated starts, controls and deterministic observation times up to $t$. Put
\[
 A_R=\max(1,C(1+V+2RV)^b),\qquad
 \ell_R=2A_R\ceil{3L_R/\log 2}.
\]
At an observation time $u\le\ell_R$ use \eqref{eq:A} directly. Otherwise look back over $[u-\ell_R,u]$. The following three cases cover an exceedance at $u$.

\smallskip\noindent\emph{(i) A visit to $U$.} Restart at the first visit and use \eqref{eq:A} with duration $\ell_R$. That estimate holds conditionally at a stopping time by the same compensation and row bounds.

\smallskip\noindent\emph{(ii) No visit to $U$ and no crossing of $2R$.} Apply \eqref{eq:R} at successive deterministic block boundaries. From a stock below $2R$, conditional Markov inequality bounds the chance of missing $U$ for the next $2A_R$ by $1/2$. The entire surviving event therefore costs at most $e^{-3L_R}$ in probability.

\smallskip\noindent\emph{(iii) No visit to $U$ and a visit to $2R$ or higher.} Either the window starts there or a jump starts in $[2R-q/V,2R)$ in concentration units. By its compensator, for large $R$ the probability is bounded by
\[
 P(V,R)p_t(3R/2),\qquad P(V,R)=1+CV(1+2R)^q\ell_R .
\]
Deterministic-time bounds suffice inside the integral, since the left limit and the current state agree almost everywhere in time. With $0<\xi<\zeta$, use \eqref{eq:A} with slack $\xi/2$ and absorb polynomial factors. We have
\[
 p_t(R)\le e^{-(1-\xi)L_R}+\one_{\{t>\ell_R\}}P(V,R)p_t(3R/2).
\]
Stop the recursion when $\ell_{(3/2)^jR}\ge t$, which takes finitely many steps for each $t$. At that radius the indicator vanishes, leaving the first term alone as the base case. With $a=1-\zeta$ increase $R_0$ so $e^{-(\zeta-\xi)L_R}\le1/2$ and $P(V,R)e^{-aL_R/2}\le1/2$ uniformly. Since $L_{3R/2}\ge3L_R/2$, backward induction yields $p_t(R)\le e^{-aL_R}$ for every $t$.

Apply this one-time conclusion with smaller slack. A window crossing has probability at most
\[
 p_{t+H}(R)+HCV(1+R)^q p_{t+H}(R-q/V).
\]
The shift changes $L_R$ by at most $q(1+\log R)$. Absorbing this and the polynomial factors proves \eqref{eq:B}.

At fixed $V$ the one-time bounds make the time averages from a bounded start tight on the countable class. A subsequence converges in total variation, and translating the averaging interval proves invariance. Irreducibility gives uniqueness. For Markov rates of fixed period use the same argument for the period skeleton. Positive lower rates along a finite word and a final hold give irreducibility of that skeleton. Evolving the invariant law to each phase preserves the one-time estimate by the corresponding averages. Apply the window compensator again in either regime. General predictable policies need not have a stationary law.
\end{proof}

\paragraph{Optimality across networks.}
For $\varnothing\rightleftarrows X$ with rates $V,n$, equilibrium is Poisson of mean $V$. From zero the law after one unit of time is Poisson of mean $(1-e^{-1})V$, by independent survival of immigrants. Either law has log mass $-L_R+O(VR+\log(VR))$ at $\ceil{RV}$ by Stirling's formula. Survivors from any starting population can only increase the count. Thus each successive unit interval ends above or at the threshold with conditional probability at least $p=\exp[-L_R-O(VR+\log(VR))]$. A window containing $m$ consecutive unit intervals has crossing probability at least $1-(1-p)^m$. Together with \eqref{eq:A} from zero or \eqref{eq:B} in equilibrium this gives, for $H=e^{\gamma L_R}$ and $0\le\gamma<1$,
\[
 -L_R^{-1}\log\PP(\text{crossing in the window})\longrightarrow 1-\gamma
 \quad(R\to\infty).
\]
In equilibrium the upper bound also follows directly from the Poisson tail and crossing intensity. For $\gamma>1$ the probability tends to one. There is no universal critical-window assertion at $\gamma=1$. A bounded class can have zero crossing probability.

\section{Logarithmic prices and finite path families}\label{sec:price}
We now prove Theorem~\ref{th:M}. Write $\tilde d$ for the hidden dimension. A projected transition retains its label, so that its output is specified. Reversing a word by lifted returns changes the sign of its output. On a class with no nonzero closed output, integrate output along paths to obtain a potential $P$. Then $h=x^{-\theta P}$ solves \eqref{eq:M} with equality. Call the remaining stocks \emph{active}. From any active stock one can reach a negative-output cycle and return by reversing the access path. The set of such stocks is upward closed, since any word translates by unused stock. We work on this set only. We use Dickson's lemma repeatedly: every subset of $\N^m$ has finitely many coordinatewise minimal elements, as every infinite sequence has an infinite coordinatewise nondecreasing subsequence by successive extraction. In particular there is a finite list of negative-output closed words, one at each minimal active stock, supplying such a word at every active stock by translation.

\paragraph{How the finite proof works.}
The population is fixed on any one class, but it can be arbitrarily large across classes. The proof separates the dependence on the counts from the dependence on the reaction graph.
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item \emph{Freeze the counts on a logarithmic scale.} When $z_m$ is close to $\log_x(l_m+1)$, the enabled factorial $(l)_a$ is close to $x^{z\cdot a}$ up to a small power of $x$. We call $z$ a price. At fixed price the powers in the drift depend only on the label.
\item \emph{Reduce large prices.} A finite sequence of maps slides prices into a bounded region. At a given fractional part of the initial price only finitely many terminal prices occur.
\item \emph{Build the test and reverse the maps.} Section~\ref{sec:undo} first favors transitions that prepare a decrease. To restore large prices it first makes the projections exact on the fastest transitions. We then truncate their smallest contributions. A bound on the number of distinct test values replaces a bound on path length.
\item \emph{Sum over prices.} Section~\ref{sec:glue} gives the largest weights to tests whose prices fit the current counts. Because the selected prices have only finitely many fractional parts, one threshold on $x$ works at every total.
\end{enumerate}

For a nonnegative vector $z$ of logarithmic prices set $u=i+z\cdot a$, $u'=i'+z\cdot a'$ and $\e=1-\theta$. Define
\begin{equation}\label{eq:D}
 D_e^zg(l)=x^{\e u+\theta u'}g(l')-x^u g(l).
\end{equation}
For the test $x^{\theta z\cdot l}g(l)$ the drift in \eqref{eq:M} divided by $x^{\theta z\cdot l}$ is the sum of these terms multiplied by $\kappa_e(l)(l)_a x^{-z\cdot a}$. The following estimate separates the drift scale from the test itself. Write $\{z\}$ for the coordinatewise fractional parts.

\begin{lem}[Price estimate]\label{le:price}
For every sufficiently small fixed $\e>0$ there exist a constant $K$ and a function $\bb(l,z)$ uniformly Lipschitz in $z$ for the $\ell^1$ norm, with $\bb(l,0)=0$, having the following property. For each fractional vector there are $\eta>0$ and a threshold on $x$. Above that threshold, at every price of that type there is a function $g>0$ on all active stocks such that
\begin{equation}\label{eq:price}
 |D_e^z g(l)|\le x^{\bb(l,z)+K},\qquad
 \sum_e c_eD_e^zg(l)\le -x^{\bb(l,z)-K}
 \quad (x^{-\eta}\le c_e\le x^\eta).
\end{equation}
All row sums and edge estimates concern enabled labels. Neither the tolerance nor the threshold depends on the integer parts of the price or the hidden total.
\end{lem}

\emph{Scope.} Lean verifies the construction through the final factorial estimate, including the choice of directions and uniform restoration (Appendix~\ref{ap:formal}).

The two bounds in \eqref{eq:price} serve different purposes. The signed sum pays for errors at other prices. The absolute bound controls how large those errors can be. Both use the same exponent $\bb$ so that nearby prices can be compared.

\begin{center}\small
\begin{tabular}{@{}lp{.74\linewidth}@{}}
\toprule
Symbol & Role in the finite proof\\\midrule
$z,\omega$ & Price vector and unit direction along which it is reduced\\
$s,T,\lambda$ & Price norms before and after reduction, and amount removed $s-T$\\
$w$ & Unchanged residual vector $z-s\omega=z_*-T\omega$\\
$u,v,m$ & Source powers at price $z$, along $\omega$, and at the residual price\\
$b_\omega(l),j$ & Best directional record and source index $j=v-b_\omega(l)$\\
$\bb(l,z)$ & Exponent setting the scale of the drift estimates\\
$P,F_h$ & Potential and exact test on a component of indices at least $h$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Records along a direction}\label{sec:record}
Fix a nonnegative vector $\omega$ with $|\omega|=1$ and put $v=\omega\cdot a$. We need a word that can be followed without amplifying errors when a large price component is restored. Start at $l_0=l$ and write $l_n$ for the stock before step $n$, numbered from zero. The \emph{record} at that step is
\[
 v_n-\sum_{k<n}(v'_k-v_k)=v_n-\omega\cdot(l_n-l_0).
\]
The subtraction accounts for the price change already accumulated along the word. A lower bound on every record will keep the corresponding error exponent nonpositive in \eqref{eq:transport}.

Consider a finite prefix followed by infinite repetition of a closed projected word of negative output. Let $b_\omega(l)$, abbreviated $b(l)$, be the supremum of the minimum record over these choices. We only need the prefix and first period, since the sum of the $v$ increments on a period vanishes. In fact the argument through the finite list in Lemma~\ref{le:records} works whenever the increment sum on each negative-output period is nonpositive. Later we use this observation with source score $u$ instead of $v$. The first step and the finite negative words above give upper and lower bounds uniform in $l,\omega$. Translation makes $b$ nondecreasing.

Prepend an arrow to a word at its target, or its lifted return to a word at its source. Along the return consecutive complexes agree, so each return record before the appended word equals $v'$. Thus
\[
 b(l)\ge\min(v,b(l')-v'+v),\qquad
 b(l')\ge\min(v',b(l)+v'-v).
\]
Consequently the indices
\[
 j=v-b(l),\qquad j'=v'-b(l')
\]
are either both nonpositive or equal and positive. In the latter case the whole lifted return has the same index, by the same inequalities at consecutive steps.

\begin{lem}\label{le:records}
At fixed $\omega$, $b$ has finite range on all active stocks. A finite list of attaining words suffices. For each positive index $h$, the steps with $j\ge h$ form a graph with zero output on every closed walk, representable by a finite weakly reversible reaction graph with one added control particle.
\end{lem}
\begin{proof}
All positive excesses $b(l)-v$ are bounded away from zero by some $\gamma>0$. Indeed for each source use the finitely many minimal stocks of the upward set $b>v$ and monotonicity. Take any $\gamma>0$ if the set of excesses is empty.

\emph{Why the supremum is attained.} Suppose it is not attained at $l$. Follow a witness whose records all exceed $b(l)-\gamma$. Its first source must satisfy $v\ge b(l)$ by the gap. The return inequality gives $b(l')\ge b(l)+v'-v$. Strict inequality would give a suffix with minimum above $b(l)+v'-v$, hence attainment at $l$ by prepending the edge. Equality with attainment at $l'$ would do the same. Thus equality holds without attainment, and the suffix still lies within $\gamma$ of its own supremum. Repeat through the prefix and one period, viewing the period from any cyclic starting point. Each step transmits the current height exactly and its source covers that height. Telescoping gives records at least $b(l)$ throughout, a contradiction.

Until a first nonpositive index the records equal initial $b$ plus current index by telescoping. On an attaining word this first index must be zero, since a negative one loses at least $\gamma$ and an entirely positive prefix and period would improve $b$.

Partition the bounded range into bands narrower than $\gamma$. For the minimal stocks in each band retain an attaining prefix through the first zero. Translate to a larger stock in the same band. Its records are unchanged, all at least the smaller value of $b$ and the last equal to it. A negative index before a zero would contradict the width of the band. A zero must therefore occur no later than the retained endpoint. Thus the larger $b$ equals a record in a finite list. For each attained value take full witnesses at its minimal stocks and translate.

A closed walk on indices at least $h$ with nonzero output could be oriented negatively by the lifted returns. Repetition would improve its starting $b$ by at least $h$. For the finite representation introduce a particle with types indexed by the finitely many $b$ values. For every arrow and type $b$ at which that fast step occurs, add to the projected arrow the type change $b\to b+v'-v$. From a correctly typed stock the type remains correct. No other condition is required besides availability of $a$ and the type, since $v-b$ decides the cut. Each included arrow has its lifted return at the same index. This proves the assertion.
\end{proof}

\paragraph{Stability needed to choose directions.}
By Lemma~\ref{le:records}, finitely many formulas suffice for the values of $b$, the indices and the records of the chosen witnesses. Each is an integer linear form in $\omega$. Restrict temporarily to the smallest rational linear subspace containing $\omega$, namely the common kernel of all rational linear forms vanishing there. All exact equalities persist. In a relative neighborhood the finitely many strict comparisons among value formulas, indices and witness records persist as well. Evaluating the old stockwise formulas at a nearby direction gives lower bounds by the same attaining words. For the upper bound any admissible word must eventually leave the old positive-index graph, by Lemma~\ref{le:records}. Up to the first nonpositive index the candidate values telescope, so that step's record is at most the proposed starting value. Thus the formulas are exact throughout the relative neighborhood. The graphs and word lengths stay fixed there, and the gaps between distinct positive indices and the distances of nonzero indices from zero have positive common lower bounds. In particular rational centers can be taken arbitrarily close within that subspace, without a loss depending on their denominators. One way to see this last point is to apply the same $\mathbb Q$-linear map $\mathbb R\to\mathbb Q$ to every coordinate. Choose a basis over $\mathbb Q$ containing $1$, fix $1$ and approximate the finitely many other basis elements used in the coordinates by rationals. Extend linearly, sending unused basis elements to zero. This preserves every rational linear relation exactly, including normalization, while changing the finitely many strict comparisons arbitrarily little.

\subsection{Short moves between stock levels}\label{sec:triples}
On any component at a positive cut let $P$ be the potential, normalized to minimum zero, whose increments are
\[
 (i'-i)+w\cdot(a'-a)
\]
for any real vector $w$. It exists by Lemma~\ref{le:records}. We need a finite list of words independent of $w$ and total, from which a descending word can be chosen at every nonminimum. Between minima we need a concatenation of listed words each of endpoint increment zero.

Call $b(y)$ the type of $y$. A fast word starting at $y$ remains legal at a larger stock of the same type. Indeed, the source and type decide the cut and the type update is deterministic. For each ordered pair of types retain one forward word for each Dickson-minimal triple $(c,a,b)$ with $a\ne b$ and $c+a,c+b$ communicating at those respective types. Here the vector $b$ denotes a residual stock. Given communicating $y,z$, start with $(C,A,B)=(0,y,z)$. While $A\ne B$, choose a minimal triple below the current one matching both endpoint types and replace
\[
 (C,A,B)\ \longmapsto\ (C+a,A-a,B-b).
\]
The first endpoint stays $y$. From $C+B$ run the return word translated by $C-c+B-b\ge0$. It ends at $C+a+B-b$ with the type of $y$, so the translated forward word is legal there. Thus the new endpoints still communicate. The residual size $|A|+|B|$ decreases. Reading the replacements backwards gives a path from $y$ to $z$. Crucially each chosen forward word was separately legal at $y$ since $c+a\le C+A=y$. Its score is unchanged by translation. If $P(z)<P(y)$ one such word descends at $y$. If both are minima each score is nonnegative and their sum zero, so every score vanishes. Prefix scores of any listed word are bounded by $C(1+|w|)$ in absolute value, uniformly also in the relative neighborhoods just described.

\subsection{Continuous reductions to bounded prices}\label{sec:reduce}
For a rational center $\omega$ as above, a sufficiently large integer $D$ and a positive integer cutoff $T_0$, put
\begin{equation}\label{eq:map}
\begin{gathered}
 s=|z|,\qquad w=z-s\omega,\qquad
 \lambda=\max\{0,\min(s-T_0,s-D|w|)\},\\
 T=s-\lambda,\qquad z_*=z-\lambda \omega=w+T\omega .
\end{gathered}
\end{equation}
Geometrically, a price above the cutoff and inside the cone $|z-s\omega|<s/D$ moves parallel to $-\omega$. Its residual vector $w$ stays fixed. It stops at the cutoff or at the cone wall, whichever it meets first (Figure~\ref{fig:cone}). Outside the cone it stays put.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1.12cm,y=1.02cm,font=\small,>=Latex]
\fill[sea!9] (0,0)--(4.7,2.82)--(4.7,3.45)--(2.07,3.45)--cycle;
\fill[ink!13] (0,0)--(2,0)--(0,2)--cycle;
\draw[->,ink] (0,0)--(5,0) node[right] {$z_1$};
\draw[->,ink] (0,0)--(0,3.65) node[above] {$z_2$};
\draw[sea] (2.07,3.45)--(0,0)--(4.7,2.82);
\draw[ink,dashed] (0,0)--(3.45,3.45) node[right] {$\omega$};
\draw[ink] (0,2)--(2,0);
\node[ink] at (.7,.27) {$|z|\le T_0$};
\foreach \a/\b/\c/\d in {3.5/2.5/2.5/1.5,2/2.4/.8/1.2}{
\fill[rust] (\a,\b) circle (1.8pt);
\draw[rust,very thick,->] (\a,\b)--(\c,\d);
\fill[rust] (\c,\d) circle (1.8pt);}
\node[above,rust] at (2,2.4) {$z^{(1)}$};
\node[rust] at (.39,.99) {$z_*^{(1)}$};
\node[above,rust] at (3.5,2.5) {$z^{(2)}$};
\node[below,rust] at (2.5,1.5) {$z_*^{(2)}$};
\node[anchor=west,text width=6.4cm,align=left] at (5.6,2.6) {\textbf{(1) Cutoff first.} From $(2,2.4)$ the price reaches $(0.8,1.2)$, where the coordinate sum is $2$.};
\node[anchor=west,text width=6.4cm,align=left] at (5.6,1.05) {\textbf{(2) Wall first.} From $(3.5,2.5)$ it reaches $(2.5,1.5)$. The sum is still $4$, but the price now lies on the line $3z_1=5z_2$.};
\end{tikzpicture}
\caption{Two reductions with $\omega=(1/2,1/2)$, $D=4$ and $T_0=2$. The example illustrates the geometry of \eqref{eq:map}. The proof may require narrower cones.}\label{fig:cone}
\end{figure}

Take $D$ greater than the reciprocal of every positive coordinate of $\omega$. The output stays in the orthant, since at a nontrivial move $T\ge T_0$ and $|w|\le T/D$, and a zero coordinate of $\omega$ is unchanged. All further lower bounds on $D$ in Section~\ref{sec:undo} involve only the uniform local gaps and word lengths above. The reciprocal bound is also locally uniform within the rational subspace, where zero coordinates remain zero.

\begin{lem}\label{le:cover}
A finite sequence of maps \eqref{eq:map}, with centers and widths chosen before $T_0$, reduces every price to norm at most $T_0$. At fixed input fractional vector all intermediate prices have only finitely many fractional vectors.
\end{lem}
\begin{proof}
Start with the whole space and work at each stage on a finite union of rational linear subspaces containing all the prices still above cutoff. For each unit simplex point in the union choose a rational center in its smallest rational subspace. Its open $\ell^1$ ball of radius $1/D$ can contain the point and miss every space of the current family not containing that point. Indeed first choose $D$ large enough using local uniformity and distance from the nonincident spaces, then approximate the point sufficiently closely. All spaces containing the point contain the center. Take a finite subcover on the simplex in this union.

Apply the associated maps in succession. A price stays in each of its original incident subspaces since a map moving it has center there. If the final norm is above cutoff at least one map has moved it, since an unchanged point would lie in a covering ball. At the last move it lands on $|z_*-T\omega|=T/D$. With $T=\sum_i(z_*)_i$, this lies in a finite union of rational linear hyperplanes, one per choice of signs. Each hyperplane misses $\omega$ and so cuts the incident space properly. Intersecting these planes with their incident spaces reduces the maximal dimension. Iterate to dimension zero. Finally each map has finitely many rational affine pieces, giving the fractional-part assertion.
\end{proof}

Write $n_*$ for the number of maps. Starting with drift exponent zero at the final bounded price, define it backwards at each stage by
\begin{equation}\label{eq:budget}
 \bb(l,z)=\bb_*(l,z_*)+\e\lambda b_\omega(l).
\end{equation}
Here the star denotes the remaining sequence of maps. This gives a uniformly Lipschitz function since the maps and removed lengths are Lipschitz and $|b_\omega|\le C_b$. The norm decreases by $\lambda$, so $|\bb(l,z)|\le\e C_b |z|$.

\section{Proof of the price estimate}\label{sec:undo}
The order of constants is recorded in Table~\ref{tab:choices}. We use $\theta\ge1/2$. At each center choose $\delta\in(0,1]$ below all nonzero absolute indices and all gaps between distinct positive indices, ignoring empty lists. For $m=i+w\cdot a$, choose $D$ locally and ultimately $T_0$ large enough that
\begin{equation}\label{eq:small}
 |m|,\quad \left|\sum_{\text{prefix}}\del m\right|\ \le\ \delta T/1000
\end{equation}
for every nontrivial move, every complex, every word of Section~\ref{sec:triples} and every attaining witness through its first period. Here $\del m=m'-m$. This is possible since the bounds are at most a local constant times $1+T/D$. Choose $T_0$ also so $(10+2n_*)/T_0\le\delta/1000$ at every center. Require $2\e C_b\le\delta/1000$ there. One more upper bound on $\e$ occurs at the base.

\begin{table}[tb]\centering
\caption{Order of choices for the uniform test.}\label{tab:choices}
\small
\begin{tabular}{@{}p{.29\linewidth}p{.65\linewidth}@{}}
\toprule
Choice & What is fixed when it is made\\ \midrule
Centers, gaps and $D$ & Graph, local word lists and the current incident spaces\\
$T_0$ & Entire finite sequence of reductions\\
$0<\e<\e_0$ & Graph, centers, gaps, $T_0$ and bounded-price height bound\\
$\eta$ and price threshold & Fixed $\e$ and one input fractional vector\\
Affine list & Periodic tolerance function from the price estimate\\
Final $x_0$ & Coefficient box and finitely many fractional types\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Bounded prices and discounted preparation}\label{sec:prep}
At a fixed initial fractional vector there are only finitely many final bounded prices. At each such $z$ use the records of Section~\ref{sec:record} with $u=i+z\cdot a$ in place of $v$. Call the optimal minimum $Q(l)$ the bounded-price height. We give the signed preparation argument in detail, using the height method of \cite{CC}.

\emph{Attainment and range of $Q$.} The accumulated score on a closed word now equals its output. Every negative-output period therefore has negative increment sum. Later repetitions improve its records. The attainment and finite-range arguments of Lemma~\ref{le:records} apply verbatim. The first step and the original finite library give $|Q|\le C_Q(1+T_0)$. Require $\e C_Q(1+T_0)\le1$.

Prepending an edge and its return gives the same inequalities as for $b$. In particular with
\[
 o=u-Q(l),\qquad G=Q(l')-Q(l)-(u'-u)
\]
we call $o$ the order and $G$ the drop. The return inequalities give $G\ge\min(0,o)$ and $o>0$ forces $G=0$. Translation again gives monotonicity. In fact an optimal word must meet a drop $G>0$ at order zero after level steps $G=0$, $o\ge0$. Until the drop the records telescope, excluding a negative order, and continuing forever without a drop again contradicts boundedness.

\emph{Preparation cost $\tau$.} A level step alone gives no decrease. We break ties by favoring stocks that require less preparation before a drop. Define the preparation cost $\tau$ as the minimum of $1+\sum x^{-o}$ along the level preparation up to, but excluding, the drop. For each initial $Q$ take the minimal pairs consisting of a stock and the vector of multiplicities of its preparatory orders. Take one word for each such pair. Translating to a larger stock of the same initial $Q$ preserves the orders until a possible earlier drop: the successor $Q$ can only increase, and positive order forces equality. The original drop, if reached, is still strict. A dominating pair therefore has cost at least that of a translated prefix. Dickson's lemma gives the minimum among finitely many formulas. Let $M$ bound the retained lengths and $N$ bound the number of cost ranks.

A level edge of order $o\ge0$ increases $\tau$ by at most $C x^{-o}$, by its lifted return. At positive order all return steps have that same order and are level. At order zero the return stays level at zero until it closes or encounters a drop. The first step of a nonempty minimizing preparation decreases $\tau$ by at least $x^{-o}$ by the suffix comparison.

\emph{Discounted correction $\del$.} Let $\gamma\in(0,1]$ separate nonzero orders and gaps $G$ from zero. At each pressure rank the finitely many realized costs afresh, assigning ties the same rank. Sort the distinct costs $1=\tau_0<\cdots<\tau_k$. At rank $j$ define the discounted correction $\del$ by
\[
 \sigma=\frac{\e\gamma}{2(N+1)},\quad
 \del(l)=\frac{\sum_{b=1}^j x^{-b\sigma}(\tau_b-\tau_{b-1})}{4(1+M)},
 \qquad g(l)=x^{-\theta Q(l)}(1+\del(l)).
\]
Here $0\le\del\le1/4$. Dividing \eqref{eq:D} by $x^{\e Q(l)}$ gives
\[
 x^o\left[x^{-\theta G}(1+\del(l'))-(1+\del(l))\right].
\]
At rank zero a drop saves a fixed positive amount for large $x$. At rank $j>0$ the first optimal step saves at least $c x^{-j\sigma}$ because the crossed discount factors are at least $x^{-j\sigma}$. On a level step of nonnegative order, the factor $x^o$ cancels $x^{-o}$ in both directions of the cost comparison. Any increase thus costs at most $C x^{-(j+1)\sigma}$. Negative orders contribute at most $C x^{-\e\gamma}$. Thus with $\eta\le\sigma/4$ the total saving in these units is at least $x^{-1}$ for sufficiently large $x$. The individual absolute terms are bounded, using the two directions of the cost comparison at positive orders. This proves \eqref{eq:price} at the base with $K=3$. Use the minimum tolerance over the finite base prices of the given input type, also taking $\eta\le1$.

\paragraph{Auxiliary induction estimates.}
Two minima of the same potential may be separated by an arbitrarily long path. Summing even a small error once per step would reintroduce dependence on the population. We will instead count how many distinguishable values the test takes along that path.

At each price of norm $s$ we maintain positivity of $g$ and the bound
\[
 \#\{g(l):l\text{ active}\}\le \exp(C(1+s)).
\]
The constants are uniform for each input fractional type, over all hidden totals together. The base has only finitely many heights and cost ranks. In the induction we will discard small contributions only after exploiting their exact cancellation.

\subsection{Restoring a price component}
Undo one nontrivial reduction \eqref{eq:map}. Let $g_*$ be the test at $z_*$, write $b=b_\omega$ and put $f(l)=x^{\theta T b(l)}g_*(l)$. With $j=v-b(l)$ and $j'=v'-b(l')$, division of \eqref{eq:D} at $z_*$ by $x^{\e T b(l)}$ gives
\begin{equation}\label{eq:scaled}
 E_e^T f=x^{\e(m+Tj)+\theta(m'+Tj')}f(l')-x^{m+Tj}f(l).
\end{equation}
Use the same notation at $s$ in place of $T$. We increase $K$ by at most two per map. Thus $K\le3+2n_*$ and \eqref{eq:price}, \eqref{eq:budget} imply
\begin{equation}\label{eq:room}
 |E_e^T f|\le x^{\delta T/100},\qquad
 \sum_e c_e E_e^T f\le -x^{-\delta T/100}.
\end{equation}
Indeed $|\bb_*(l,z_*)|\le\e C_bT$ and $|b(l)|\le C_b$, so the exponent loss per side is at most $2\e C_bT+K\le\delta T/100$ by the choices following \eqref{eq:small}. The more precise common exponent here is $\bb_*(l,z_*)-\e Tb(l)$, before adding or subtracting $K$.

\paragraph{Transport along an attaining word.}
We first show $f\le x^{\delta T/40}$. At $z_*$ write $u=m+Tv$. Along the attaining word for $b(l_0)$ put $S_n=\sum_{k<n}\del u_k$, with steps numbered from zero. Iterating \eqref{eq:D} gives
\begin{equation}\label{eq:transport}
 g_*(l_0)=x^{\theta S_J}g_*(l_J)
     -\sum_{n<J}x^{\theta S_n-u_n}D_{e_n}^{z_*}g_*(l_n).
\end{equation}
After multiplication by $x^{\theta T b(l_0)}$ the $T$ part of the exponent in each transported error satisfies
\[
 T\left[\theta b(l_0)+\theta\sum_{k<n}\del v_k-v_n\right]
 \le -\e T v_n\le0 .
\]
For the prefix and first period use \eqref{eq:small} and $|\bb_*|+K\le\delta T/100$. Each subsequent period contributes a factor at most $x^{-\theta}$. At fixed class the terminal term tends to zero along complete periods. Summing the geometric series, with the uniform first-period length bound, proves the claimed estimate for large $x$.

\paragraph{Projection on a fast component.}
For a positive index $h$ use the component of steps $j\ge h$ containing $l$. Choose one minimum $y$ of the potential $P$ of $\del m$ for that component, normalized by $P(y)=0$. Define
\[
 F_h(l)=x^{-\theta P(l)} f(y).
\]
Both $E^T$ and $E^s$ annihilate this function on fast steps. We claim
\begin{equation}\label{eq:projection}
 |F_h(l)-f(l)|\le x^{-Th+\delta T/10}.
\end{equation}
On a fast step $j=j'\ge h$. By \eqref{eq:scaled}--\eqref{eq:room} the error in the relation $f(l)=x^{\theta\del m}f(l')$ is at most $x^{-Th+\delta T/50}$. Across one word of Section~\ref{sec:triples} the error is at most $x^{-Th+\delta T/30}$ by \eqref{eq:small}. Descend to a minimum by such words. Every strict descent has size bounded below away from zero for the given type: the vectors $w=z-s\omega$ have finitely many fractional parts by the rational maps and centers, and each listed word has integer displacement and output. Consecutive transported errors therefore sum geometrically, independently of the number of descents.

\smallskip\noindent\emph{Erasing loops in the values of the test.}
To compare the resulting minimum to $y$, concatenate words of endpoint score zero. Consecutive endpoint values differ by at most $x^{-Th+\delta T/30}$. The values of $f$ form a set of size at most $\exp(C(1+T))$, by induction and the finite range of $b$. When two endpoints have the same value, erase the intervening loop in the sequence of values. Every surviving increment was an original increment. The resulting walk has fewer steps than the number of distinct values. Hence its accumulated error is at most $\exp(C(1+T)) x^{-Th+\delta T/30}$, with this exponential factor at most $x^{\delta T/30}$ for large $x$ uniformly in $T\ge T_0$. Combining with descent proves \eqref{eq:projection}. The number of states on the path has disappeared from the estimate.

\paragraph{Recombination.}
Restoring the norm from $T$ to $s=T+\lambda$ amplifies a term of positive index $h$ by $x^{\lambda h}$. We want only a fraction $x^{-\lambda h}$ of the mixture to contribute on that edge. The projections at cuts up to $h$ vanish under its operator, so we can assign them the remaining weight.

List the positive indices as $h_1<\cdots<h_N$ and put $h_0=0$. Define
\begin{equation}\label{eq:mix}
 a_i=x^{-\lambda h_i},\qquad
 f_+=a_N f+\sum_{i=1}^N(a_{i-1}-a_i)F_{h_i}.
\end{equation}
The coefficients sum to one and are nonnegative, with $a_N>0$. The empty list gives $f_+=f$.
On an edge of index $h_j>0$, $E^s=E^T/a_j$ and all projections through $j$ vanish under that operator. The remaining coefficients sum to $a_j$, giving
\[
 E_e^s f_+-E_e^T f=
 \sum_{i>j}\frac{a_{i-1}-a_i}{a_j}E_e^T(F_{h_i}-f).
\]
Each coefficient is at most one. Each term before its coefficient is bounded in absolute value by
$2x^{T(h_j-h_i)+\delta T/10+\delta T/1000}$ by \eqref{eq:projection}.

It remains to treat $j,j'\le0$. First, by convexity and \eqref{eq:projection},
\[
 |f_+-f|\le\max_{1\le i\le N}|F_{h_i}-f|\le x^{-\delta T+\delta T/10}
\]
when $N>0$, with zero error otherwise. Replacing $f$ by $f_+$ in $E^s$ therefore costs at most $2x^{-\delta T+\delta T/10+\delta T/1000}$.

Now hold $f$ fixed and write $E^t_e f=A_t-B_t$ for the two nonnegative terms in \eqref{eq:scaled} at $t=T,s$. Both decrease weakly as $t$ increases. Thus
\[
 \begin{aligned}
 A_s-B_s&\le A_T-B_T+(B_T-B_s),\\
 |A_s-B_s|&\le\max(A_T,B_T)=|A_T-B_T|+\min(A_T,B_T).
 \end{aligned}
\]
If $j<0$, then $B_T\le x^{-\delta T+\delta T/1000+\delta T/40}$ controls both errors. If $j=0$ and $j'<0$, then $B_s=B_T$ and $A_T\le x^{-\theta\delta T+\delta T/1000+\delta T/40}$. When both indices vanish neither term changes. Thus in every case
\[
 E_e^s f_+\le E_e^T f+x^{-\delta T/3},\qquad
 |E_e^s f_+|\le |E_e^T f|+x^{-\delta T/3}.
\]
The absolute change itself need not be small.

\paragraph{Truncation at the restored scale.}
Let $J$ be the largest positive index, or zero if the list is empty. In \eqref{eq:mix} replace $F_h$ by zero wherever its potential $P_h$ exceeds $Us$, with $U=2(J+2)$. Denote the resulting mixture by $\widehat f_+$ and take $g(l)=x^{-\theta sb(l)}\widehat f_+(l)$. The term $a_N f$ keeps it positive. Since $f\le x^{\delta T/40}$ and the weights sum to one,
\[
 |\widehat f_+-f_+|\le x^{\delta T/40-\theta Us},\qquad
 |E_e^s(\widehat f_+-f_+)|\le
 2x^{Js+\delta T/1000+\delta T/40-\theta Us}\le 2x^{-s}.
\]
The second bound uses \eqref{eq:scaled}, $\theta\ge1/2$ and $\delta T\le s$. This explains the use of $s$ in the cutoff. A cutoff proportional to $T$ alone would have to absorb the factor $x^{Js}$ even when $s/T$ is arbitrarily large.

The two errors $x^{-\delta T/3}+2x^{-s}$, summed with $c_e\le x^\eta$ and $\eta\le1$, cost less than half the saving in \eqref{eq:room}. They are also smaller than the absolute allowance at the precise common exponent. Restoring $x^{\e s b(l)}$ changes that exponent by $\e(s-T)b(l)$ as required by \eqref{eq:budget}. This proves \eqref{eq:price} with $K$ increased by at most two.

\paragraph{Counting values.}
Each retained $P_h$ is a sum of descent sizes from the finite list of Section~\ref{sec:triples}. At each price there are at most $L$ such sizes, each positive size at least $\rho>0$ uniformly for the type, by the fractional-part argument above. At most $(1+\lfloor Us/\rho\rfloor)^L$ multiplicity vectors occur. Each vector and one value of $f(y)$ determine the projected value, with one extra possibility for a discarded term. The number of possibilities per cut is therefore at most $1+(1+\lfloor Us/\rho\rfloor)^L\exp(C(1+T))$. Since $T\le s$, its logarithm is $O(1+s)$. Adding these logarithms over the bounded number of cuts and including the choices of $b(l)$ and $f(l)$ proves the induction. This proves Lemma~\ref{le:price}.

\section{From prices to factorial rows}\label{sec:glue}
We adapt the layered construction of \cite[Section 8]{PD}. The unbounded interval of exponents and the control on fractional types will be essential. To see how the selection works, write $Y_i=x^{-p_i}$. The smallest exponent corresponds to the largest coordinate, which has the most influence on $r\cdot Y$. We fit that coordinate first and recurse on all the others. We do not have to predict which coordinate will dominate. Offering every permutation makes an incorrect assignment expensive unless either the slopes or the exponents are nearly tied.

\begin{lem}[Affine selection]\label{le:affine}
Let $E\colon \R^{\tilde d}\to(0,1/8]$ be periodic under integer translations. There is a countable list of slopes $r\ge0$ with finitely many fractional vectors, uniformly bounded multiplicity per unit cube and offsets $c_r(x)$ such that the minimum of $r\cdot Y+c_r(x)$ is attained for $Y_i>0$. Write $p_i=-\log_x Y_i$. For $p_i\ge0$, any member within $o(\min_i Y_i)$ of the minimum satisfies $\norm{r-p}_\infty<E(r)$ as $x\to\infty$, uniformly in the exponents. In fact there is a fixed $\lambda>0$ such that one threshold suffices for all $p\ge0$ and all labels with excess at most $\lambda\min_i Y_i$.
\end{lem}
\begin{proof}
We prove a stronger assertion by induction on dimension $d=\tilde d$. Allow a lower endpoint $a\ge0$ for slopes. For some $\alpha,\lambda>0$ the fit holds for $p_i\ge a-\alpha$ and excess at most $\lambda\min_iY_i$, for all sufficiently large $x$. Require also that all offsets lie in $[0,Cx^{-a-\Delta}]$ for some $C,\Delta>0$, and that the flat slope $a\one$ occurs with the same offset in every representation. Taking $a=0$ proves the lemma.

\emph{Centers and smaller families.} For each candidate center $t\in[a,a+1)$ take the induction hypothesis in dimension $d-1$ with endpoint $t$ and tolerance
\[
 E_t(v)=\tfrac14\min_{\pi} E(\pi(t,v)),
\]
where $\pi$ runs over all permutations. Write $f_t$ for the flat offset and $\alpha_t,\lambda_t,C_t,\Delta_t$ for the resulting constants. The minimum $e_t$ of $E_t$ on this list is positive by periodicity and finiteness of fractional types. For $d=1$ use one empty vector of offset zero, $e_t=E(t)/4$ and arbitrary positive constants. Choose $0<s_t<\min(e_t,\alpha_t,\Delta_t)/4$. At $t+n$ for integers $n\ge0$ translate the list by $n\one$ and multiply its offsets by $x^{-n}$. Subtracting the common linear term and rescaling replaces $Y$ by $x^nY$, preserving the relative error allowance and all fit constants.

Choose an increasing finite chain of centers from $a$ to $a+1$ whose successive open neighborhoods of radii $s_t$ overlap strictly between centers. Indeed the supremum of centers reachable from $a$ is reachable by a step from a sufficiently close predecessor if necessary, and can be extended unless it is $a+1$. Repeat by integer shifts, merging endpoints. Write $t_0=a<t_1<\cdots$ for the centers, with $N$ steps per period. Choose periodic cuts $q_j$ between successive centers in the overlaps, so $q_{j+N}=q_j+1$.

\emph{Joining the costs.} At $t=t_j$ offer every permutation of $(t,v)$ for each child slope $v$, with offset
\[
 o_j+c_v-f_t,\qquad o_j=\frac{\sum_{k=0}^{N-1}x^{-q_{j+k}}}{1-x^{-1}}.
\]
The flat label at this center costs exactly $t\sum_iY_i+o_j$. Raising the center one step saves $o_j-o_{j+1}=x^{-q_j}$ in flat offset. Since $q_j<t+\Delta_t$, we have $|c_v-f_t|\le x^{-q_j}/4$ for large $x$, uniformly by periodicity. Also $x^{-q_j}\le o_j\le 2Nx^{-q_j}$. This gives the asserted positive offsets with $\Delta=q_0-a$. Every representation of $a\one$ uses the initial center and a flat child. The minimum slope coordinate is the center, so only boundedly many centers contribute to any unit cube. Induction and the finite set of permutations give the cube and fractional-type assertions. For $Y>0$ any cost cutoff bounds each slope coordinate, giving attainment.

\emph{Locating the largest coordinate.} Let $h>0$ be the minimum center spacing. Choose $\sigma>0$ below all selected $s_t$, take $\alpha=\sigma$ and choose $0<\lambda\le\min(h/2,\sigma,\min_t\lambda_t)$. Consider a label at center $t_j$ within $\delta=\lambda\min_iY_i$ of optimal. Let $m$ minimize $p_i$. Then
\[
 q_{j-1}-\sigma\le p_m\le q_j+\sigma,
\]
using $a-\alpha$ on the left at $j=0$. Below this interval the preceding flat label saves at least $hY_m$ in linear cost while paying at most $5x^{-q_{j-1}}/4$ in extra offset. Above it the next flat label saves at least $3x^{-q_j}/4$ in offset while paying at most $dY_m$ in extra linear cost. In either case the net gain exceeds $\delta$ for large $x$. Thus $|p_m-t|\le 2s_t$, which already suffices in dimension one.

\emph{Removing a coordinate, including ties.} Suppose the adjoined $t$ occupies position $i$. Swap $i$ and $m$ at unchanged offset. The saving satisfies
\[
 0\le (r_m-t)(Y_m-Y_i)\le\delta.
\]
The swapped label is still within $\delta$ of optimal. Delete position $m$ and order the remaining entries as in the child. Every child competitor can be reinserted with the same permutation. Cancelling $tY_m+o_j-f_t$ leaves the same absolute allowance $\delta$, at most $\lambda_t$ times the smallest remaining coordinate. Every remaining exponent is at least $t-2s_t\ge t-\alpha_t$. Hence the swapped fit holds with error at most $E_t(v)$ throughout.

If $p_i-p_m\le 2s_t$, undo the swap by comparing exponents. In particular $|t-p_i|\le4s_t<e_t\le E_t(v)$. Otherwise $Y_m\ge2Y_i$ for large $x$, and the saving bound gives $r_m-t\le\delta/Y_i\le\sigma$, so compare slopes instead. In either case the original error is at most $E_t(v)+2s_t<E(r)$. All thresholds require only finitely many choices over one period.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:M}]
Choose $E(r)<\eta/(8(p+1))$ at fractional type $\{-r\}$ of Lemma~\ref{le:price}, where $p$ again denotes hidden degree. Take $\lambda$ from Lemma~\ref{le:affine}. For hidden total $k$ use padding $L_P=2(1+1/\lambda)\log x$ and choose an integer $M$ with $x^M>4(k+L_P+1)$. Apply the affine comparison to $Y=(l+L_P\one)/x^M$. Keep $r_i\le M+1$ for every coordinate and set
\[
 z=M\one-r,\qquad A_z(l)=z\cdot(l+L_P\one)-x^M c_r(x).
\]
Maximizing $A_z$ is equivalent to minimizing the original affine expression. Every optimizer, including those for the perturbations below, is retained by the $1/8$ tolerance. For prices down to $-1$ use Lemma~\ref{le:price} at $z+\one$ and subtract $p$ from its drift exponent, since both terms of \eqref{eq:D} acquire a factor $x^p$ in that shift. This preserves the Lipschitz property and fractional types. The retained list is finite. Only finitely many thresholds on $x$ occur over all totals. The padding also leaves room for a perturbation of half its size in any one coordinate.

Let $z_*$ maximize $A_z$ and write $A_*=A_{z_*}$. If $A_*-A_z\le\log x$, the affine residual is at most $x^{-M}\log x\le\lambda\min_iY_i$, so $z$ fits $\log_x(l_i+L_P)$ to the prescribed tolerance. Replacing $L_P$ by one costs $o(1)$ in log scale. Each enabled falling factor lies between $(l_i+1)/(p+1)$ and $l_i+1$. Therefore $\kappa_e(l)(l)_a x^{-z\cdot a}$ lies in the required interval of \eqref{eq:price} for large $x$. At any label, even far away, its magnitude is at most $x^{C(1+D)}$ with $D=\norm{z-z_*}_\infty$ by comparison with the maximizing label.

Perturb the padded count by $\pm L_P/2$ in a coordinate of largest discrepancy, favoring $z$ against $z_*$. The new optimizer differs from $z_*$ in that coordinate by at most one by the two fits and the factor-two perturbation. Its new advantage over $z_*$ is at most $L_P/2$ by original optimality. Hence
\[
 A_*-A_z\ge (L_P/2)(D-1).
\]
Take $h(l)=\sum_z x^{\theta A_z(l)}g_z(l)$, with the same list and functions at successors. The maximizing term saves at least $x^{\theta A_*+\bb(l,z_*)-K}$ and every near term has the correct sign. By the absolute estimate in \eqref{eq:price} and the Lipschitz bound, a far term relative to that saving costs at most
\[
 x^{C'(1+D)-\theta(A_*-A_z)}.
\]
For $D\le2$ there are boundedly many terms, each at most $x^{3C'-\theta\log x}$. For $D>2$ the gap is at least $L_P D/4$ and the number of labels per unit shell grows at most polynomially in $D$. The resulting geometric sum is $o(1)$ uniformly in $M,k$. Each enabled step stays in its projected class. We can therefore combine these tests with the potentials on the other classes to obtain one $h$ on all stocks satisfying \eqref{eq:M}. All restrictions on $\e$ before the rank discount were upper bounds, so every sufficiently small fixed positive $\e$ works.
\end{proof}

\section{Consequences for moments and truncation}\label{sec:consequences}
For every $0<\alpha<1$, under the assumptions of Theorem~\ref{th:B},
\[
 \sup_{s,k,t}\E_s\exp\{\alpha |N_t|\log_+(|N_t|/V)\}\le e^{C_\alpha V},
\]
with the same bound in equilibrium and the exponent defined as zero at count zero. Use \eqref{eq:B} at $H=0$ with $1-\zeta>\alpha$. Below $R_0V$ the weight is at most $\exp(\alpha V R_0\log R_0)$. For larger counts $m$, take $R=m/V$ in the probability bound. The weight then cancels part of the tail exponent, leaving
\[
 \sum_{m\ge R_0V}(m/V)^{-(1-\zeta-\alpha)m}
 \le \sum_{m\ge R_0V} R_0^{-(1-\zeta-\alpha)m}.
\] This uses uniformity in both parameters. Conversely Markov's inequality with $\alpha>1-\zeta$ recovers the one-time estimate from this family of moments.

A finite calculation can stop at the first attempted entry into $|n|\ge\ceil{VR}$. Couple the truncated path to the original until that time. The error for an event on $[0,H]$ is bounded by \eqref{eq:A}, and for a functional bounded in absolute value by $M$ it is at most $2M$ times that bound. For a late window one can use \eqref{eq:B} if the original window-start law and controller history are used, adding any error in their initialization. This gives no general comparison between independently equilibrated truncated and infinite systems.
\section{A one-day crossing under uncertain rates}\label{sec:risk}
How much can the rates vary if the chance of doubling the total concentration in one day must stay below one in a million? The general theorem gives no numerical onset radius. For the following two-species model, a one-dimensional comparison and directed rounding give a concrete answer: about $14.35\%$ independent relative variation in the rates.

Take seconds and micromolar concentration units, $V=600$ counts per micromolar, corresponding to $600/602.214076\simeq0.99632$ fL by the SI definition of the mole \cite{BIPM}. Start at total 600 with any composition, for instance $(240,360)$. Reaching 1200 counts, including equality, means reaching $2\,\mu{\rm M}$. For $p_1=2/5,p_2=3/5$ take the nominal rates
\[
\begin{array}{lcc}
\toprule
\text{Pair}&\text{Addition of }X_i&\text{Removal of }X_i\\
\midrule
\varnothing\rightleftarrows X_i &0.4p_i V&0.8n_i\\
X_j\rightleftarrows X_j+X_i &0.8p_i n_j&
 0.4 n_i(n_j-\one_{\{i=j\}})/V\\
\bottomrule
\end{array}
\]
for every ordered pair including $i=j$. Each directed label can be multiplied predictably by any factor in $[1-\delta,1+\delta]$, $0\le\delta<1$, independently of the other choices. This is a mathematical uncertainty set for a well-mixed model, with no distributional or empirical assumption on those factors.

At total $n$, the upward intensity is at most $b_n$ and the downward intensity at least $d_n$, where
\[
 b_n=(1+\delta)(0.4V+0.8n),\qquad
 d_n=(1-\delta)n(0.8+0.4(n-1)/V).
\]
Increasing every addition and decreasing every removal attains both endpoints. This constant policy makes the total a birth--death chain $X$. Its hitting probability before a given deadline is increasing in the initial count, by running two copies independently until they meet and together thereafter. Unit jumps preserve the order. Consequently the backward hitting value on the finite interval with absorbing threshold is a supersolution for every allowed history-dependent row, by the two intensity inequalities. Stopped compensation proves optimality even when the competing total is not Markov.

\subsection{An enclosure without a reflecting boundary}
Put $K=1200$, $T=86400$ and $p(i)=\PP_i(\tau_K\le T)$ for the adverse total chain, with $\tau_K$ now denoting the count hitting time. Define
\[
 w_0=1,\quad w_{n+1}=w_n b_n/d_{n+1},\quad
 D_n=\frac{\sum_{a=0}^{n}w_a}{w_n b_n},\quad
 S_j=\sum_{n<\min(j,K)}D_n,\quad M=S_K .
\]
Detailed balance gives $b_nD_n-d_nD_{n-1}=1$ with $D_{-1}=0$. To see why these increments work, let $u_n$ be the mean time at $n$ up to $\tau_K\wedge T$ and $r_n=\PP_i(\tau_K>T,X_T>n)$. Count the net crossings of each cut:
\[
 p(i)+r_n=\one_{\{n<i\}}+b_nu_n-d_{n+1}u_{n+1},\qquad 0\le n<K.
\]
This is compensation for the indicator of counts above $n$. Multiplying by $D_n$ and summing telescopes, since $u_K=0$:
\[
 Mp(i)+\sum_{n<K}D_n r_n=S_i+\E_i(\tau_K\wedge T).
\]
Dropping the nonnegative residual gives the upper bound. From zero, the stopped time has mean at least $T(1-p(0))$. The residual is $\E_0[\one_{\{\tau_K>T\}}S_{X_T}]$, at most $B=\E_\pi S_X$ for the unrestricted stationary law $\pi$. Indeed, on survival the paths coincide with the unrestricted chain from zero, which is dominated by a stationary copy under the ordered coupling. Thus
\begin{equation}\label{eq:cert}
 \max\{0,(T-B)/(M+T)\}\le p(0)\le p(i)
          \le\min\{1,(T+S_i)/M\}.
\end{equation}
The unrestricted chain is nonexplosive by Theorem~\ref{th:A}. Its stationary weights $w_n$ satisfy detailed balance and their ratios tend to zero.
The ratio
$\rho_n=(1+\delta)V(V+2n)/[(1-\delta)(n+1)(2V+n)]$
decreases for $V\ge2$ by cross multiplication. In all reported rows $\rho_K<1$, giving
\[
 B\le B^+=
 \frac{\sum_{n<K}w_n S_n+M w_K/(1-\rho_K)}
      {\sum_{n<K}w_n}.
\]
For larger variations one may continue summation until the ratios fall below one.

\begin{table}[tb]\centering
\caption{Outward-rounded bounds on the worst probability of reaching 1200 counts from 600 by 86\,400 seconds.}\label{tab:risk}
\begin{tabular}{@{}rrr@{}}
\toprule
Independent variation&Lower bound&Upper bound\\\midrule
$\pm10\%$ &$2.16837\times 10^{-19}$ &$2.16865\times 10^{-19}$\\
$\pm14\%$ &$1.40825\times 10^{-7}$ &$1.40843\times 10^{-7}$\\
$\pm14.347258\%$ &$9.99877\times 10^{-7}$ &$9.99998\times 10^{-7}$\\
$\pm14.347281\%$ &$1.000004\times 10^{-6}$ &$1.000126\times 10^{-6}$\\
$\pm15\%$ &$3.30955\times 10^{-5}$ &$3.31006\times 10^{-5}$\\\bottomrule
\end{tabular}
\end{table}
\begin{figure}[tb]
\centering\includegraphics[width=\linewidth]{risk.pdf}
\caption{Bounds from \eqref{eq:cert} at sampled variations, joined to guide the eye. The curves nearly coincide on the log scale. At right, zero is the target and the shaded interval brackets the critical variation. The horizontal coordinates 58 and 81 correspond to the two interior rows straddling the target in Table~\ref{tab:risk}.}\label{fig:risk}
\end{figure}

For reproducibility, express $\delta=u/v$ exactly. With denominator $5Vv$ the rate numerators are $(v+u)V(2V+4n)$ and $(v-u)n(4V+2(n-1))$. Iterate $D_n=(1+d_nD_{n-1})/b_n$ from $D_{-1}=0$ and accumulate the positive sums for $M,S_i,B^+$. Round each operation both down and up, using integer differences for the tail denominator. Use an upper numerator and lower denominator for $B^+$ and the upper probability. For the lower probability subtract the upper $B^+$, round down and divide by an upper denominator when positive. The 85-digit intervals nest inside the 60-digit ones. Table~\ref{tab:risk} rounds the latter outwards.

The optimum is nondecreasing by nesting of the policy sets and analytic in $\delta$ by the finite killed matrix exponential. The distinct values exclude a plateau. Hence the unique variation giving probability $10^{-6}$ satisfies
\[
 \boxed{0.14347258<\delta_*<0.14347281}.
\]
At $14\%$ every allowed policy meets the target. At $15\%$ the constant adverse policy violates it. The bracket quantifies numerical accuracy for a total-count event. It gives no species-specific guarantee or experimentally calibrated tolerance.

\subsection{A sharp tail from level balance}\label{sec:balance}
The same weights give a case in which the stationary exponent can be obtained directly. Suppose $b_n\ge0$, $d_{n+1}>0$ and
\[
 cV\le (n+1)b_n/d_{n+1}\le aV,\qquad 0<c\le a .
\]
Multiplying ratios gives $(cV)^n/n!\le w_n\le(aV)^n/n!$. Normalization therefore produces the unique probability law solving adjacent balance. For $R\ge1$ and $N=\ceil{VR}$,
\[
 e^{-aV}(cV/N)^N\le\pi_N\le\pi[N,\infty)
 \le R^{-N}\sum_{n\ge0}R^nw_n\le R^{-N}e^{aVR}.
\]
Both logarithms are $-VR\log R+O_{a,c}(VR)$ uniformly for $V\ge1$. In our example $(n+1)b_n/d_{n+1}$ equals $V(1+\delta)(V+2n)/[(1-\delta)(2V+n)]$, so $c=1/2$ and $a=6$ work for the whole interval $0\le\delta\le1/2$.

There is a related first-passage estimate even without level balance. Stop at $N+1$ starting at $s\le N$. Let $U_n,D_n^{\rm out}$ be the expected numbers of upward and downward departures from level $n$ before stopping or the deadline. For $s\le n\le N$ the net cut flow $U_n-D_{n+1}^{\rm out}$ dominates the hit probability $p$. If $nU_n\le A D_n^{\rm out}$ for $s<n\le N$, $A>0$, $s\le A$ and $U_s\le W$, then $s!\le A^s$ starts the induction and $D_n^{\rm out}\le U_{n-1}$ gives $U_n n!\le WA^n$ at each subsequent level. For any $R>0$, the last cut gives $pR^N\le U_NR^N\le W(AR)^N/N!\le We^{AR}$. For immigration bounded by $A$ and per-particle removal at least one, take $W=AT$.

\paragraph{Scope.}
Lean constructs the normalized law and proves the two-sided exponent in \leanname{adverse_law}. It also checks the cut estimates and geometric remainder. Compensation, stochastic ordering, the identification of the invariant law and the directed-rounding calculation are separate.
\clearpage

\appendix
\section{Stationary potentials up to the boundary}\label{ap:rate}
Suppose eligible autonomous models in the fixed family satisfy \eqref{eq:R}, $V\to\infty$ and $c_V\to c>0$. Use $\mathcal P=(c+S)\cap[0,\infty)^d$. On the class $\Gamma_V$ put $I_V(n)=-V^{-1}\log\pi_V(n)$.

\begin{thm}\label{th:ldp}
There is a subsequence and a continuous finite $I$ on $\mathcal P$ such that $I_V(n_V)\to I(x)$ whenever $n_V\in\Gamma_V$ and $n_V/V\to x$ along that subsequence. Extended by infinity off $\mathcal P$, $I$ is a good rate function for the stationary concentration laws along the subsequence at speed $V$, with minimum zero. For unbounded $\mathcal P$,
\[
 \liminf_{\substack{x\in \mathcal P\\|x|\to\infty}}\frac{I(x)}{|x|\log|x|}\ge1.
\]
For fixed positive rate constants $I$ is nonincreasing along deterministic solutions and solves the stationary Hamilton--Jacobi equation in the viscosity sense on the strictly positive part of $\mathcal P$.
\end{thm}

\smallskip\noindent\emph{Proof idea and scope.}
A uniform modulus of continuity transfers point probabilities to the boundary. This appendix is a conventional argument under \eqref{eq:R}.

\begin{proof}
We first prove, on every fixed bounded concentration ball, for $h=1+|n-m|\le\delta_0 V$ and sufficiently large $V$,
\begin{equation}\label{eq:mod}
 |I_V(n)-I_V(m)|\le C(h/V)(1+\log(V/h)).
\end{equation}
Single-state classes require no comparison. For any legal step $u\to v$, stationary point balance implies $\pi_V(v)q_{\rm out}(v)\ge\pi_V(u)\lambda_e(u)$, where $q_{\rm out}$ is total outgoing intensity. This follows by balancing entries and exits of a single state, with only finitely many possible predecessors. On an enlarged fixed ball $q_{\rm out}\le CV$.

Choose $a>0$ below one quarter of the uniform lower bound on anchor concentrations. For $n$ put $J=\{i:n_i<aV\}$. If $J$ is nonempty, project the reactions onto $J$. The stocks from which a legal projected word gains at least one in every projected coordinate form an upward set containing $n_J$, by the path to the anchor. For each subset take fixed witnesses at its finitely many minimal stocks. Let $m_{\rm lift}=h+h_0$ for a fixed large integer $h_0$ to be chosen. Repeat a suitable witness $m_{\rm lift}$ times. The outside counts stay at least $aV/2$ including all prefixes for small enough $\delta_0$ and large $V$, since the witness lengths are uniformly bounded. This also covers prefixes of the fixed lifted returns. On repetition $j=0,\ldots,m_{\rm lift}-1$ every projected falling factor used is at least $j+1$. In the reverse traversal the unused stock still contains those $j$ extra particles in every projected coordinate. Thus each direction incurs log probability cost by point balance at most
\[
 C\sum_{j=1}^{m_{\rm lift}}(1+\log(V/j))\le C' h(1+\log(V/h)).
\]
If $J$ is empty no lift is needed. Do this separately at both endpoints.

The lifted stocks are at least $m_{\rm lift}$ from every face and differ by $O(m_{\rm lift})$ in the full jump lattice $\cL=\sum_e\mathbb Z\nu_e$. Choose a lattice basis. Each signed basis vector is realized by a fixed word from sufficiently rich stock, since a negative increment can be executed by a return word. Basis coefficients of the displacement are integers of magnitude $O(m_{\rm lift})$ by a fixed linear inverse. Round along the segment as for the anchor, using these basis words. This uses $O(m_{\rm lift})$ steps and deviates from the segment by a fixed constant including prefixes. Choose $h_0$ larger than twice this constant plus twice the maximum reactant count. All rescaled factors on either traversal are then at least $c' h/V$. The point-balance cost gives \eqref{eq:mod}. For endpoints farther apart in the same bounded ball, lift each by a fixed small fraction of $V$ repetitions instead. The connecting segment has a positive concentration reserve and uses $O(V)$ steps, giving $O(V)$ total log cost.

By the stationary estimate, a fixed ball carries at least half the mass for large $V$. Some stock there has mass at least $c' V^{-d}$. The preceding comparisons bound $I_V$ uniformly on each larger ball. Every bounded concentration limit belongs to $\mathcal P$. Conversely for $x\in \mathcal P$ first take $x_\alpha=(1-\alpha)x+\alpha c$ with $\alpha>0$. Translate by $c_V-c$, express the displacement in counts from the anchor in the lattice basis, and round along the segment. Its concentration reserve stays positive for fixed $\alpha$, so this gives class points converging to $x_\alpha$. Diagonalization as $\alpha\downarrow0$ covers the faces.

Choose approximating class points on a countable dense set and extract a diagonal subsequence. The estimate \eqref{eq:mod} gives a continuous extension, and finite nets on each compact ball give the asserted convergence along all convergent sequences of class points. A maximizing-mass stock in the fixed ball yields minimum zero after passage to a limit point. For an open set a single approximating stock gives the large-deviation lower bound. For a compact set use its polynomial number of lattice points times their largest mass and pass to a convergent subsequence of the maximizing locations. Exponential tightness extends this upper bound to closed sets. For each fixed slack apply \eqref{eq:B} in stationarity to radii just below $|x|$ above the corresponding threshold and let them increase to $|x|$. Letting the slack decrease proves the growth bound. The extension is lower semicontinuous with compact sublevels.

For fixed coefficients let $\phi_t x$ solve $\dot x=\sum_e k_e x^{y_e}\nu_e$. The orthant is invariant by the signs on its faces, and the affine slice is preserved. Before any finite maximal existence time, stop on a ball containing the trajectory with room to spare. The scaled drift converges uniformly there to the polynomial vector field with error $O(1/V)$, and the stopped martingale has expected quadratic variation $O(1/V)$ on fixed time intervals. The maximal inequality and Gr\"onwall's lemma give convergence in probability to the trajectory from approximating points. By stationarity any closed neighborhood of $\phi_t x$ has mass at least $\pi_V(n_V)(1-o(1))$. The closed-set bound and shrinking neighborhoods give $I(\phi_t x)\le I(x)$. Compact sublevels exclude finite-time blow-up.

Finally take a smooth test $\psi$ at a strict local maximum of $I-\psi$ in the positive slice. Extend it smoothly to the ambient space. Lattice maximizers of $I_V(n)-\psi(n/V)$ on a small closed neighborhood converge to the contact point by the approximation just proved. All predecessors $n-\nu_e$ there are legal and in the class by lifted returns. Hence
\[
 \frac{\pi_V(n-\nu_e)}{\pi_V(n)}
 \ge \exp\!\left(V[\psi(n/V)-\psi((n-\nu_e)/V)]\right).
\]
At these stocks the stationary balance equation is
\[
 \sum_e\pi_V(n-\nu_e)\lambda_e(n-\nu_e)
   =\pi_V(n)\sum_e\lambda_e(n).
\]
Divide by $V\pi_V(n)$ and pass to the limit. The resulting inequality is
\[
 \HH(x,\nabla\psi)=\sum_e k_e x^{y_e}
   \big(\exp(\nabla\psi\cdot\nu_e)-1\big)\le0.
\]
At lower contacts it reverses. Strictness may be enforced by a vanishing-gradient quadratic perturbation. Only tangent derivatives enter, which proves the viscosity assertion.
\end{proof}

No boundary condition, strict Lyapunov property or uniqueness follows here. In fact alternating immigration coefficients one and two along integer volumes, with unit per-particle death, gives stationary Poisson means $V$ and $2V$. A small closed neighborhood of concentration one has limiting upper log probability zero, whereas a slightly larger open neighborhood separated from two has strictly negative lower log probability on the volume scale. The two large-deviation bounds would contradict each other for any common rate.

\clearpage
\section{Scope of the formal proofs}\label{ap:formal}
The \href{https://github.com/lixiviant-ai/palomar-sharp-concentration-tails/tree/4d4b78e3220b26dd69dc0943aed19352ddbfd68f}{Lean~4.35 sources (\texttt{4d4b78e3220b})} contain eleven comparison theorems in the namespace \texttt{ReactionNetworks.Tails}. The two central results construct a test and apply it to a jump law.

\paragraph{One test for all stocks (Theorem~\ref{th:M}).}
The declaration \leanname{uniform_finite_test} starts with a finite weakly reversible graph of common hidden degree. It constructs the potential in the zero-output case and carries out the record, reduction, restoration and affine selection arguments in the active case. It first chooses a tilt interval. For each tilt there and each $r\ge0$ it gives a threshold for $X=\log x$. Above it one positive function works at every stock and for every row with coefficients in $[e^{-r},e^r]$. Any finite collection of fixed positive coefficient intervals fits in such a box. No bound on the hidden total enters the threshold.

\paragraph{The input law (Theorem~\ref{th:A}).}
The declaration \leanname{jump_sharp_crossing} uses a finite random list of jumps stopped at the first crossing or the deadline $H$. It records measurable stocks, labels and times, checks for enabled jumps in the definition of a legal path, and allows a jump exactly at $H$. For every stock $n$ below the boundary, label $e$ and deterministic interval $(a,b]$ with $0\le a\le b$, the law supplies the identity
\[
 \mathbb E J_{n,e}((a,b]) =
 \mathbb E\int_{(a,b]\cap(0,\tau_R\wedge H]}
 \mathbf 1_{\{N_{t-}=n\}}\lambda_e(t,n)\,dt .
\]
Here $J_{n,e}$ counts stopped jumps from $n$ with that label. Both random variables must be integrable. Coefficients lie in the box and are pathwise integrable on bounded intervals. These are the first-moment data used from compensation. Lean derives the discounted comparisons, constructs the reset network and proves the event bound. It takes a law as input. Constructing a process from a predictable policy and developing the filtration theory of compensators lie outside this statement.

\paragraph{From prefixes to one process.}
In \leanname{jump_consequences} the stopped lists for every $R\ge1$ and $H\ge0$ are prefixes of one sequence, with unused times set to $+\infty$. A prefix ending below the boundary includes all jumps through $H$. The definition permits finite accumulation across increasing radii. Lean excludes it almost surely and proves both \eqref{eq:A} and the exponential-horizon conclusion for $V\ge1$. Labels are nonempty for padding. The empty network is immediate separately.

\paragraph{Further results.}
The declaration \leanname{late_from_blocks} proves the recursion given the probability comparisons and block estimates. Section~9's \leanname{enclosure_upper}, \leanname{enclosure_lower} and \leanname{stationary_majorant} give analytic bounds under the stated cut or ratio hypotheses. In Section~9.2, \leanname{flux_crossing} bounds the probability of reaching $N+1$ from $s\le N$ given the cut and rate inequalities. The declarations \leanname{adverse_law}, \leanname{flux_sharp_upper} and \leanname{flux_sharp_lower} give the normalized level law and matching tail exponents at one stationary observation. The rescaling for $V<1$, the discrete jump budget, the probabilistic late-window comparisons, recovery and anchor arguments, invariant and periodic law identification, growing-window optimality, decimal certification, Section~8 and Appendix~A remain outside Lean.

\paragraph{Authorship and AI use.}
The author directed the research. GPT-6.3 Astra and Gemini Neon assisted with mathematical arguments, numerical checks, writing and Lean formalization. The statement alignment is self-assessed. No independent human verification is claimed.\ifx\PalomarID\empty\else\space Palomar identifier \PalomarID.\fi

\end{document}